\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\Bi}{Bi}
\newcommand{\dd}{\,d}
\newcommand{\mt}{\widetilde M}
\newcommand{\pt}{\widetilde p}
\newcommand{\dt}{\widetilde\Delta}
\newcommand{\rc}{R_{\rm cut}}

\allowdisplaybreaks
\title{A uniform quantization rule for the full spectrum of generalized Hilbert matrices}
\author{Sultan Zhanakhmetov\\ \small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{Working draft, 31 December 2026}
\begin{document}\maketitle
\begin{abstract}
For fixed $\alpha\ge 1/2$ we give a single implicit approximation to all eigenvalues of $(1/(i+j+\alpha))_{0\le i,j<n}$ with uniform relative error $o(1)$. The rule combines a gamma phase, two elliptic integrals of the spectral parameter and a factorial correction at the smallest eigenvalues. We match two earlier asymptotic regimes by controlling a long interval of small phase steps and a pair of coalescing turning points. At fixed distance from the bottom we compute the first correction and show why the proposed rule generally cannot have uniform relative error $O(1/n)$. A local calculation for weighted Cauchy matrices explains the factorial ratios.
\end{abstract}

\section{The rule}
Can a single equation locate both the largest eigenvalue of a Hilbert matrix and its smallest one to vanishing relative error? The difficulty lies in what it means to miss an index. Near the top, many levels occupy a short interval. Near the bottom, moving by just one place can multiply the answer by a factor of order $n$.

We order the eigenvalues and scale the dimension as follows.
\[
 H_{n,\alpha}=\left(\frac1{i+j+\alpha}\right)_{0\le i,j<n},\quad
 \lambda_1\ge\cdots\ge\lambda_n,\qquad
 \sigma=(\alpha-1)/2,\quad N=n+\sigma,\quad h=N^{-1}.
\]
Fix $\alpha\ge1/2$ and put $L=\log N$. Three descriptions of this spectrum suggest how to construct such an equation.

\paragraph{Top.} For $k=O(L)$ the phase rule of \cite{upper} determines a bounded parameter $a$ from $aL+\theta_\alpha(a)=(k-1/2)\pi$. The corresponding approximation is $\pi\sech(\pi a)$. The phase matters even though the term $aL$ has the larger derivative.

\paragraph{Bulk.} When $k/n$ stays in a compact subinterval of $(0,1)$, the count $Q$ selects a point $M_k$ and the action $S$ gives $2\pi e^{-NS(M_k)}$ \cite{central}. Here an error of order one in the count can change the leading multiplier. To retain the phase at the top without counting it twice, we subtract its large-$a$ approximation from the exact phase and add the difference to the elliptic count.

\paragraph{Bottom.} Write $j=n-k$. When $j$ stays bounded, the ratios between consecutive levels are governed by a factorial. Replacing that factorial by its large-$j$ approximation would leave a fixed error at the very last level. The factor $R_j$ below keeps it exact.

\paragraph{The common scale.} Euler's reflection formula and Stirling's formula give
\[
 |\Gamma(1/2+ia)|^2=\pi\sech(\pi a)
 =\frac{2\pi e^{-\pi a}}{1+e^{-2\pi a}}\sim 2\pi e^{-\pi a}\qquad(a\to\infty).
\]
Thus setting $\pi a=NS$ matches the two scales, including the constant. Section~2 recovers the same $2\pi$ independently from the normalization of two recurrences.

We use the continuous logarithm of $\Gamma$ in the right half-plane, real on the positive axis. For $a>0$, with $b=\alpha-1/2$, put
\begin{align*}
 \vartheta(a)&=3a\log2+\Im(\log\Gamma(1+ia)-2\log\Gamma(1/2+ia)),\\
 \theta_\alpha(a)&=\vartheta(a)+
 \begin{cases}0,&b=0,\\
 -\pi/2+\Im(\log\Gamma(1+ia)-\log\Gamma(b+ia)),&b>0,\end{cases}\\
 \theta_\alpha^\infty(a)&=a\log(8e/a)-(\alpha-1)\pi/2 .
\end{align*}
For $0<M<1$ let $t_\pm=(1\pm\sqrt{1-M})/2$, $m=t_-/t_+$ and
$K(m)=\int_0^{\pi/2}(1-m\sin^2 v)^{-1/2}\dd v$. Define $Q(0)=S(0)=0$ by continuity and
\begin{equation}\label{qs}
 Q'(M)=\frac{K(1-m)}{2\pi\sqrt{Mt_+}},\qquad
 S'(M)=\frac{K(m)}{\sqrt{Mt_+}}.
\end{equation}
Then $Q(1)=1$ and $S_1=S(1)=4\log(1+\sqrt2)$ by \cite[Sec.~1]{central}. Set
\[
 j=n-k,\quad l_j=j+\tfrac12,\quad
 R_j=\sqrt{2\pi}\frac{l_j^{l_j}e^{-l_j}}{j!},\qquad
 NQ(M_k)=k+\alpha/2-1=N-l_j .
\]
The index $j$ starts at zero.
\begin{theorem}\label{main}
For all sufficiently large $n$, for each $1\le k\le n$ there is a unique $\widehat M\in(0,1)$ satisfying
\begin{equation}\label{rule}
 \pi NQ(\widehat M)+\theta_\alpha(a)-\theta_\alpha^\infty(a)
 =\pi(k+\alpha/2-1),\qquad a=NS(\widehat M)/\pi.
\end{equation}
With this value of $a$,
\begin{equation}\label{full}
 \max_{1\le k\le n}\left|\log\frac{\lambda_k}
 {\pi\sech(\pi a)R_{n-k}}\right|\longrightarrow0 .
\end{equation}
\end{theorem}

The factor $R_0=\sqrt{\pi/e}$ survives even as $n$ grows. Farther from the bottom, $\log R_j=1/(24l_j)+O(l_j^{-3})$. At the top one can omit $R_j$ for greater accuracy. Section~\ref{finish} quantifies the cost of keeping a single rule.

\paragraph{Scope and prior work.}
The largest level and the distribution at fixed thresholds have classical precedents in de Bruijn and Wilf \cite{dbw} and Widom \cite{widom}. At the other end, the moment problem goes back to Szeg\H{o} \cite{sz}. The theorem on p.~342 of Widom and Wilf \cite{ww} concerns the smallest eigenvalue. Kalyabin \cite{kal} treats Hilbert-type matrices. Related problems include rational approximation on symmetric discrete sets \cite{bg}, spectral concentration for the discrete prolate matrix \cite{slep}, and the Hilbert $L$-matrix \cite{stamp}, whose entries depend on the maximum of the indices rather than their sum.

The purpose of Theorem~\ref{main} is uniform relative accuracy. The two earlier estimates \cite{upper,central} leave open both $k/L\to\infty$ with $k/n\to0$ and $j\to\infty$ with $j/n\to0$. We treat these two limits, determine the absolute normalization for bounded $j$ and exhibit a logarithmic obstruction to a uniform $O(1/N)$ error. We make no priority claim for the separate endpoint formulas.

\clearpage
\section*{Reading the spectrum}
For $n=200$ the smallest and largest levels differ by hundreds of orders of magnitude. On this scale the two traces in Figure~1 are indistinguishable. To see where the approximation loses accuracy, Figure~2 plots the signed difference of their logarithms on a scale enlarged by $N$.
\begin{figure}[h!]\centering
\includegraphics[width=.94\linewidth]{figure1.pdf}
\caption{Hilbert matrix with $n=200$, $\alpha=1$. The curve uses all 200 solutions of \eqref{rule}. Circles show every fifth level starting at the first, and the last level, from direct diagonalization at 380 decimal digits. The three bars are schematic.}
\end{figure}
\begin{figure}[h!]\centering
\includegraphics[width=.94\linewidth]{figure2.pdf}
\caption{All 200 scaled log errors, using $\lambda_k^{\rm model}=\pi\sech(\pi a)R_{n-k}$. The maximum absolute value is $0.3051$ at $k=n$. Proposition~\ref{rate} explains why this endpoint value depends on $N$ even after rescaling.}
\end{figure}
\clearpage
\section*{Idea of the proof}
The Hilbert matrix is dense, but the position of an eigenvalue and its size can be recovered from two three-term recurrences. Both have the same spectral parameter $M$. Counting sign changes for $T$ identifies its index. Comparing the last components of normalized solutions for $T$ and $J$ then recovers $\lambda_k$. An overall error in the amplitude would survive this quotient, so we work from a prescribed last value and compute the mass of each solution.

\paragraph{An ordinary turn.} At a simple turning point, the oscillatory solution on one side and the decaying solution on the other must be matched with their relative normalization intact. The angle between successive samples may itself tend to zero. We therefore compare a value and a scaled difference with the corresponding Airy pair. This gives both a mass estimate and an absolute count of zeros. The latter rules out a whole-index error that a phase comparison modulo $\pi$ could miss.

\paragraph{The upper transition.} Two difficulties occur at different positions. Along a long stretch of the grid, a constant term in the local residual would accumulate over a logarithmically large range. Replacing $M$ by $\mt=M-h^2/4$ in the oscillatory waves cancels this term in both recurrences. At the right end of $T$ the turn may lie only a few sites from the boundary. There the recurrence starts as a Laguerre recurrence. Its Bessel approximation supplies the count and amplitude needed to join the interior wave. We first take the mesh limit at a fixed matching distance, and only then let this distance grow.

\paragraph{The lower transition.} As $M$ approaches one, the allowed intervals contract at different rates. Rescaling each interval separately gives the same large parameter $\Lambda=N(1-M)$. The accuracy needed in the count is now higher because $\dd S/\dd Q$ grows logarithmically. The cut in the Airy comparison balances three errors and gives enough accuracy down to $j=N^{1/4}$.

\paragraph{The last levels.} For $j=o(N^{1/3})$ we can instead use the positive principal minors of the inverse. Their weights concentrate near $x_*=1/\sqrt2$. In a local Gaussian coordinate the leading integral is a Hermite integral, and its consecutive ratios produce the factorial. Controlling the difference between a sum of minors and the product of the leading inverse eigenvalues is essential for the first correction.

The last two ranges overlap. At the top, any sequence of indices has a subsequence on which $k/L$ stays bounded or tends to infinity. Applying the same argument to $k/n$ and to $j$ leaves precisely the cases treated in Section~\ref{finish}. This is how estimates with different local errors imply one uniform limit.
\section*{Notation}
\begin{center}\small\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}p{.31\linewidth}p{.64\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{From the series}}\\\midrule
$H_{n,\alpha},\lambda_k$ & Generalized Hilbert matrix and its $k$th largest eigenvalue.\\
$\sigma,N,h$ & $(\alpha-1)/2$, $n+\sigma$ and $1/N$.\\
$L,a$ \cite{upper} & $\log N$ and the spectral coordinate of the hyperbolic secant. Here $a$ is evaluated at the model level. It is unrelated to the curvature $a_n$ in paper 35.\\
$b,\vartheta,\theta_\alpha$ \cite{upper} & $\alpha-1/2$, the common phase and the full phase.\\
$Q,S,M$ \cite{central} & Count, action and spectral parameter. In the recurrences $M$ is the $k$th smallest eigenvalue of $h^4T$.\\
$t_\pm,K$ & Roots of $4t(1-t)=M$ and the complete elliptic integral with parameter $m$.\\
$T,J,\chi$ & Tridiagonal matrices and the normalization in \eqref{last}.\\
$A,B,\Delta$ & Limiting edge and diagonal coefficients, and the square root of the absolute discriminant.\\
$p,\kappa,x_\pm$ & Allowed angle, forbidden exponent and turning points.\\
\midrule
\multicolumn{2}{@{}l}{\textbf{New in this paper}}\\\midrule
$\theta_\alpha^\infty,R_j,S_1$ & Large-$a$ phase, factorial correction and $S(1)$.\\
$\widehat M,\mt$ & Root in \eqref{rule} and shifted parameter $M-h^2/4$. Compare with the uncorrected count point $M_k$.\\
$\rc,\Lambda$ & Airy cutoff and large parameter in a rescaled chart. In Section~5, $\Lambda=N(1-M)$.\\
$x_*,\zeta$ & Saddle location and Gaussian coordinate. The appendix allows a general saddle.\\
$\tau,\mu,\delta_M$ & $x^4/r^2$ for $J$ (zero for $T$), $M/(2h)$ and $1-M$.\\
\bottomrule
\end{tabular}\end{center}
The symbols $u,v,w,s$ are local to the subsection or calculation in which they are defined. In particular the eigenvectors in \eqref{last} do not enter the Gaussian change of variables. We reserve $z$ for the Airy coordinate.

\section{Two recurrences and their normalization}
We first translate the relative error problem into estimates for two squared norms. Only exact identities and the limiting distribution are needed here from \cite[Secs.~5,9,10]{central}. Let $M$ be the $k$th smallest eigenvalue of $h^4T$. Sites are $x=(i+\alpha/2)h$ and edges are at $x\pm h/2$. For $F=T,J$ write
\[
 A_h(x+h/2)y_{i+1}+A_h(x-h/2)y_{i-1}=(B_h(x)-M)y_i .
\]
At an endpoint we set the missing edge to zero. With $f(x)=x^2(1-x^2)$ and $f_h(x)=(x^2-\sigma^2h^2)(1-x^2)$ the coefficients are
\begin{align*}
 A_{T,h}(\xi )&=f_h(\xi ),\quad
 B_{T,h}(x)=f_h(x-h/2)+f_h(x+h/2)+2h^2(x^2-\alpha^2h^2/4),\\
 A_{J,h}(\xi )&=\frac{(\xi ^2-\sigma^2h^2)^2(1-\xi ^2)}{4\xi ^2\sqrt{1-h^2/(4\xi ^2)}},\\
 B_{J,h}(x)&=(x^2+x^4)/2+h^2(3/8+x^2/4-\sigma^2(1+x^2))\\
 &\quad+h^4(-19/32+\sigma^4/2-7\sigma^2/4-2\sigma+2\sigma^4/(4x^2-h^2)).
\end{align*}
The last fraction is zero for $\sigma=0$. Limiting pairs $(A,B)$ are $(f,2f)$ and $(f/4,(x^2+x^4)/2)$. Both errors are $O_\alpha(h^2)$ on the grid. At the right boundary the edge error is relative $O_\alpha(h^2)$.
The two matrices have the same eigenvalues. With unit eigenvectors $v,w$ of $T,J$ at this parameter the exact identity and its scalar normalization are
\begin{equation}\label{last}
 \lambda_k=\chi_{n-1}^{-2}|v_{n-1}/w_{n-1}|^2,\qquad
 \chi_{n-1}^{-2}=8\pi\,16^{-N}(1+O_\alpha(h)).
\end{equation}
The weak limit in \cite[Sec.~5.3]{central} gives $M\to0$ when $k/n\to0$ and $M\to1$ when $k/n\to1$.

For $r=\sqrt M$ the allowed intervals $(x_-,x_+)$ are $(\sqrt{t_-},\sqrt{t_+})$ and $(r,\sqrt r)$ respectively. Write
\[
 \Delta=\sqrt{|4A^2-(B-M)^2|},\quad
 p=\arccos((B-M)/(2A)),\quad
 \kappa=\operatorname{arcosh}(|B-M|/(2A))
\]
with angles inside and exponents outside. Alternating signs replaces $p$ by $\pi-p$. We use
\begin{equation}\label{actions}
 L_F=\int_{x_-}^{x_+}\!\frac{\dd x}{\Delta}=\pi Q'(M),\quad
 I_F=\int_{x_+}^1\!\kappa\dd x,\qquad
 \log16+2I_T-2I_J=S(M).
\end{equation}
Since these identities hold as functions of the parameter, their use requires no extension of the error estimates in \cite{central}. For $T$, extending $p$ by $\pi$ outside the allowed interval gives $\int_0^1 p\dd x=\pi Q(M)$.

Normalize each solution to have last value one. Our target in either moving regime is
\begin{equation}\label{mass}
 h\sum y_i^2=2F_0^2L_F(1+o(1)),\quad
 F_0=\sqrt{c_*h/(2\pi)}e^{NI_F},\quad c_{*,T}=2,\quad c_{*,J}=1/2 .
\end{equation}
Indeed the squared last component of the unit vector is then $\pi e^{-2NI_F}/(c_*L_F)$ to relative error $o(1)$. Equations \eqref{last}--\eqref{actions} give
\begin{equation}\label{actual}
 \lambda_k=2\pi e^{-NS(M)}(1+o(1)).
\end{equation}
Here the prefactor comes from $8\pi c_{*,J}/c_{*,T}=2\pi$. It agrees with the tail of the hyperbolic secant independently of the subsequent phase matching.

\section{A turning point estimate with a small angle}\label{airy}
We need to count zeros and transport amplitudes across the same turning point. When the phase step is small, two neighboring values can be almost equal, so an error estimate for one value alone is insufficient. The scaled first difference provides the second coordinate. All constants in the local argument refer to bounded scaled coordinates. Write $l$ for a coordinate length, $\delta=h/l$ for the mesh in that coordinate, $A_*$ for the edge scale, $\rho\le1$ for the angle scale, and $\Lambda=\rho/\delta\to\infty$. Use a signed coordinate $s$ measuring distance from a simple turn in these units, positive on the forbidden side. Choose signs so that $D=\pm(B-M)$ equals $2A$ at the turn. The following conditions will be checked in each application:
\[
 A/A_*\asymp1,\quad D/A-2=\rho^2s\,g(s),\quad g\asymp1,\quad
 |A_h-A|+|B_h-B|=O(A_*\delta^2).
\]
The first two profiles $A/A_*,g$ have uniformly bounded derivatives through order four. Write $\gamma^3=g(0)$,
$z=\gamma\Lambda^{2/3}s$, $u=\gamma\rho\Lambda^{-1/3}$ for the Airy coordinate and its step. Choose $R=\rc\asymp\Lambda^{1/6}$ with $2R^{3/2}/3+\pi/4$ an odd multiple of $\pi/2$, and put $\omega=\Lambda^{-1/4}$. Round the cuts $\pm R$ to the nearest nodes. The rounding costs $O(u\sqrt R)=O(\omega)$ in phase.

\subsection{Transfer away from the cuts}
Denote the local angle by $p_*$, either $p$ or $\pi-p$. In the allowed region use the two waves $\Delta^{-1/2}\exp(\pm i\int p_*\dd s/\delta)$ with a consistent direction. A change in the spectral parameter of size $O(A_*\delta^2)$ is permitted in these waves, provided the angle and amplitude use the same changed parameter. Let $s_0=R/(\gamma\Lambda^{2/3})$. For $|s|\ge s_0$ near the turn the small angle or exponent has size $\rho\sqrt{|s|}$ and derivatives of orders $i=1,2$ bounded by $C\rho |s|^{1/2-i}$. Relative derivatives of the amplitude $G_1$ are $O(|s|^{-i})$. For a step of sign $\nu=\pm1$, after removing $Ae^{i\nu p_*}$ and the wave at the site, the expansion is
\[
 1+\delta\{\nu(A'/2A+G_1'/G_1)+ip_*'/2\}+O(\delta^2/s^2).
\]
The first order terms cancel by $(A\sin p_*\,G_1^2)'=0$. The same calculation holds for real exponentials with $\sinh\kappa$.

For the oscillatory pair the absolute determinant at adjacent sites equals twice the product of amplitudes times the absolute sine of the integrated phase step. This sine is comparable to $\rho\sqrt{|s|}$. Multiplying the single residual row by the inverse pair gives a coefficient transfer $I+O(\delta^2/(\rho |s|^{5/2}))$. The error sum is $O(\Lambda^{-1}s_0^{-3/2})=O(\omega)$. Its single-step ratio to the small angle is $O(R^{-3})$. Hence in real sine and cosine coordinates the amplitude changes by a relative $O(\omega)$ and the coefficient angle by $O(\omega)$ in total. The phase including this angle advances by steps strictly between zero and $\pi$ in the increasing direction. On fixed continuations away from the turn the same proof with $|s|$ of order one applies if $\sin p_*\asymp\rho$ and the same derivative bounds hold.

For a growing solution followed inward in the forbidden region let $q_i,\widehat q_i$ be the actual and comparison forward ratios. The comparison wave has amplitude $\Delta^{-1/2}$ and grows with exponent $\kappa$ integrated inward. With $e_i=q_i/\widehat q_i-1$ the recurrence gives
\[
 e_i=-d_i+\frac{A_{h,-}}{A_{h,+}\widehat q_i\widehat q_{i-1}}
                \frac{e_{i-1}}{1+e_{i-1}},
\]
where $d_i$ is the signed residual divided by the forward term, $O(\delta^2/s^2)$. The coefficient is $e^{-2\kappa}(1+O(\delta/s))$. Given an input $O(\delta^2/\rho)$ at fixed $s>0$, induction gives $|e_i|\le C\delta^2/(\rho s^{5/2})$. Indeed the proposed bound divided by $\rho\sqrt s$ is $O(R^{-3})$ and $(\delta/s)/(\rho\sqrt s)=O(R^{-3/2})$. The remaining contraction $1-c\rho\sqrt s$ absorbs the defect for a sufficiently large fixed constant in the bound. The sum is $O(\omega)$ and the final ratio error is $O(u\sqrt R R^{-3})$.

\subsection{Transfer through the cuts}
The comparison columns at $z,z+u$ are $\Ai,\Bi$. Put $P=1+|z|$, $\xi=2(z_+)^{3/2}/3$. The function and derivative bounds are $O(P^{-1/4}e^{\pm\xi})$ and $O(P^{1/4}e^{\pm\xi})$ with the negative sign for $\Ai$ \cite[Sec.~9.7]{dlmf}. The determinant is $(u/\pi)(1+O(u\sqrt P))$ by the Wronskian. For each column the residual after division by $A$ is bounded by
\begin{equation}\label{res}
 C u^2\Lambda^{-2/3}P^{7/4}e^{\pm\xi}.
\end{equation}
In fact the centered difference has remainder $O(u^4P^{7/4}e^{\pm\xi})$ by $Y^{(4)}=2Y'+z^2Y$. The leading $u^2zY$ cancels against the linear part of $D/A-2$, whose remainder is $O(u^2\Lambda^{-2/3}P^2)$. Edge asymmetry costs $O(\delta uP^{1/4}e^{\pm\xi})$ and the central edge correction and mesh errors cost $O(\delta^2P^{-1/4}e^{\pm\xi})$. Use $\delta/u\asymp\Lambda^{-2/3}$ and $u^2=O(\Lambda^{-2/3})$.

For coefficients $(\mathfrak c_z,\mathfrak d_z)$ transfer from $z$ to $z-u$ in the norm $|\mathfrak c_z|+e^{2\xi}|\mathfrak d_z|$. The identity is nonexpanding in this direction. The inverse pair applied to \eqref{res} bounds the error entrywise by
\[
 C u\Lambda^{-2/3}P^{3/2}
 \begin{pmatrix}1&e^{2\xi}\\ e^{-2\xi}&1\end{pmatrix}.
\]
Thus the norm grows by a factor at most $1+O(\Lambda^{-2/3}R^{5/2})=1+O(\omega)$ by multiplying the step bounds. Each unweighted coefficient changes by at most $O(\omega)$ times the initial norm, by summing its increments.

Suppose the incoming wave on the right is
$F_0\Delta^{-1/2}\exp(-N\int_{x_{\rm tp}}^x\kappa\dd x)$ at the positive cut to relative error $O(\omega)$ with the ratio bound above. Here $x_{\rm tp}$ is the turn. Set
\[
 G=(2A(x_{\rm tp})\rho\gamma)^{-1/2}\Lambda^{1/6}.
\]
At the cuts the amplitude is $GR^{-1/4}(1+O(\omega))$, and the integral from the turn in mesh units is $2R^{3/2}/3+O(\Lambda^{-2/3}R^{5/2}+u\sqrt R)$. On the allowed side a parameter change as above displaces the turn by $O(\Lambda^{-2})$ in the chart. The phase change up to the cut is $O(\Lambda\Lambda^{-2}\sqrt{s_0}+\Lambda^{-2})$ by integrating the inverse square root, and the relative amplitude change is $O(\Lambda^{-2}/s_0)$.

Use value and outward difference divided by $u\sqrt R$. The ratio of the second coordinate to the first for the incoming wave is $-1+O(\omega)$ since the relative amplitude change is $O(u/R)$ and the exponent step is $u\sqrt R(1+O(s_0+u/R))$. For the Airy columns these ratios are $-1+O(\omega)$ and $1+O(\omega)$. By the positive-axis expansions of the Airy functions,
\[
 \mathfrak c_z=2\sqrt\pi F_0G(1+O(\omega)),\qquad
 e^{2\xi}|\mathfrak d_z|=O(\omega F_0G).
\]
On the left only positivity and inward increase are needed. Writing $U=\mathfrak c_z\Ai(z)$, $V=\mathfrak d_z\Bi(z)$ we have $U+V>0$ and $-(1+O(\omega))U+(1+O(\omega))V\le0$. Thus $U>0$ and $|V|\le2U$. Define the left $F_0$ by $\mathfrak c_z=2\sqrt\pi F_0G$. The weighted norm is bounded by a constant times $\mathfrak c_z$, and $\mathfrak d_z/\mathfrak c_z$ is exponentially small.

At the negative cut use the inward difference (first value minus the second) divided by $u\sqrt R$, with the same coefficients for both entries. In units $2F_0 GR^{-1/4}$ the pair is
\[
 (\sin\psi,\cos\psi)+O(\omega),\qquad \psi=2R^{3/2}/3+\pi/4.
\]
This follows from the negative-axis Airy expansions and the derivative error $O(u\sqrt R)$ in the scaled difference. The sine and cosine waves in these coordinates form an orthogonal matrix up to $O(\omega)$, since the relative amplitude change divided by the phase step is $O(R^{-3/2})$. We obtain amplitude $2F_0(1+O(\omega))$ and phase equal to the integrated angle from the turn plus $\pi/4+O(\omega)$.

\subsection{Absolute count and mass}
For the alternating solution of $T$ the variation count from an endpoint to the cut is $\lfloor\psi/\pi\rfloor$. To see this, on $[-R,1]$ after normalization the values and divided differences differ from $\Ai,\Ai'$ by $O(\omega P^{-1/4}),O(\omega P^{1/4})$, respectively. The same bounds for linear interpolation and one-sided slopes ensure that simple zeros persist on compact sets. For large $w=-z$ take intervals of phase radius $\pi/6$ about $2w^{3/2}/3+\pi/4\in\pi\mathbb z$. The derivative has fixed sign and size at least $cP^{1/4}$ on each, and the value has modulus at least $cP^{-1/4}$ outside. Because the cut stays outside these intervals, the indexing follows from $2|\xi_i|^{3/2}/3=(i-1/4)\pi+O(i^{-1})$ for the ordered negative Airy zeros \cite[Sec.~9.9]{dlmf}. Beyond $z=1$ positivity follows from inward increase, as verified below. Internal zero entries are skipped, since their neighbors have opposite signs.

In the window $|y|\le CF_0 G P^{-1/4}$, so its contribution to $h\sum y_i^2/F_0^2$ is $O(l\Lambda^{-1/3}\sqrt R/(A_*\rho))$. For the forbidden tail start at $z=1+O(u)$. In the applications $D_h-A_{h,+}-A_{h,-}\ge c A_* u^2$ from here to the endpoint. This implies positivity and increase when starting inward with positive endpoint value and a missing edge. Number the positive values $v_i$ outward from this cut. Telescoping the flux from the missing edge gives
\[
 cA_*u^2\sum_{i\ge1}v_i\le A_{1/2}(v_0-v_1)\le C A_*u v_0,
\]
by the pair bounds at $z=1$. Hence $\sum_{i\ge1}v_i^2\le C v_0^2/u$, within the same estimate.

\subsection{Starting the right-hand solution}\label{start}
Take $t=(1-x)/l_0$, $\delta_0=h/l_0\to0$, and divide both coefficients by $l_0$. Suppose the resulting profiles are $c_*t(1+O(t))$ and $D_0+O(t)$ with $D_0\asymp1$ and uniformly smooth remainders. The edge and diagonal errors in these units are respectively relative and absolute $O(\delta_0^2)$. Sites are at $(m+1/2)\delta_0$. Up to $m_0=\lfloor\delta_0^{-1/3}\rfloor$ monotonicity and the recurrence give forward ratios
$D_0(1+O((m+1)\delta_0))/(c_*(m+1)\delta_0)$.
Put $\mathcal H=D_0/(c_*\delta_0)$, $m=m_0$, $s=m+1/2$. Integrating $\kappa=\log(D_0/(c_*t))+O(t)$ and using Stirling gives the ratio to the growing wave measured from the endpoint, with $\Delta$ in original units,
\[
 (l_0D_0)^{1/2}\frac{\mathcal H^m}{m!}\left(\frac{s}{e\mathcal H}\right)^s
 (1+O(m^2\delta_0))=\sqrt{c_*h/(2\pi)}(1+O(\delta_0^{1/3})).
\]
Up to small fixed $t$, the ratio defect is $O(m^{-2})$ by the step expansion above with $|\kappa^{(i)}|\le C t^{-i}$ for $i=1,2$, after dividing by the forward term. The contraction coefficient is $O(t^2)$. Geometric convolution from initial error $O(1/m_0+m_0\delta_0)$ gives summed error $O(\delta_0^{1/3})$ and exit ratio error $O(\delta_0^2)$, splitting the sum at half the exit index. On compact continuations with exponent bounded below the latter bound persists. Measuring the wave from the turn supplies $e^{NI_F}$ in \eqref{mass}.

\section{The interval between the top and the bulk}\label{top}
Our aim is to identify the absolute phase where the bounded-parameter rule ceases to apply. The main danger is a residual that remains constant after rescaling. The shift $h^2/4$ removes it, leaving a summable error. Assume $k/\log N\to\infty$ and $k/n\to0$. We prove
\begin{equation}\label{shift}
 NQ(\mt)=k+\alpha/2-1+o(1),\qquad \mt=M-h^2/4,
\end{equation}
together with \eqref{mass}. First $r=\sqrt M\to0$ and $\mathcal R=r/h\to\infty$. For the second assertion drop the nonnegative diagonal addition in the difference form of $h^4T$. Cut at the middle and then into blocks with distance in sites from the nearer end plus one in $[2^s,2^{s+1})$. Removing links lowers the form. Internal edges are at least $c_\alpha h^2 2^{2s}$ by $f_h$. On each block of length $m\le 2^s$ the free chain has eigenvalues $4\sin^2(\pi i/(2m))$, $0\le i<m$. Thus only $O_{\alpha,C}(\log N)$ eigenvalues can lie below $Ch^2$ for fixed $C$.

\subsection{The logarithmically long part}
Use tildes for profiles at $\mt$ in the allowed waves. Take $Cr\le x\le c$ for $T$ and $Cr\le x\le c\sqrt r$ for $J$, with $C$ large and $c$ small and fixed. Here $\sin\pt\asymp r/x$ and $\dt\asymp rx$. The absolute residual of $\dt^{-1/2}e^{iN\int\pt}$ divided by $A$ times its modulus is bounded by
\begin{equation}\label{cancel}
 C_\alpha(h/x)^2(r/x+x^2+\mathbf1_{F=J}x^4/r^2).
\end{equation}
An extra constant inside the parentheses would invalidate the summation for slowly growing $\mathcal R$.

To prove \eqref{cancel}, put $v=r/x$, $w=x^2$, $\epsilon_0=h/r$, $\eta=h/x$ and $\tau =x^4/r^2$ for $J$, zero for $T$. At $x(1+t)$ replace $v,w,\tau $ by $v/(1+t),w(1+t)^2,\tau (1+t)^4$. The angle is $v$ times a regular analytic function since $B-2A$ equals $r^2\tau $ and $\mt=r^2(1-\epsilon_0^2/4)$. Amplitude ratios are analytic after removing the common power of $rx$. For a Taylor expansion in $\eta$ keep $\epsilon_0$ fixed in the angle and amplitude, write the diagonal as $2A+r^2\tau $, and insert $M-\mt=x^2\eta^2/4$ separately. The averaged step angle is $\int_0^1\pt(x(1\pm\eta t))\dd t$. After division by $x^2$ the explicit coefficients are analytic in these small variables, including $h^4/(x^2(4x^2-h^2))=\eta^4/(4-\eta^2)$. The eikonal and transport equations cancel the zeroth and first coefficients, leaving the second coefficient to be evaluated at the origin.

At $v=w=\tau =0$ the order-two coefficient comes from amplitude $x^{-1/2}$ and the diagonal minus the edge sum. For the operator with negative edges the amplitude contributes $-(A(x^{-1/2})')'/x^{-1/2}$, equal in the limit to $1/4$ for $T$ and $1/16$ for $J$. For $T$ this already gives the full coefficient because the extra diagonal contributes zero in this limit. For $J$ the coefficient of $h^2$ in the edge sum tends to $1/8+1/16-\sigma^2$ by expansion at the two half steps. The diagonal gives $3/8-\sigma^2$, leaving $3/16$. Thus in both cases the result is $1/4$, canceled by the shift. Angle derivatives in the scaled coordinate vanish at $v=0$. Analyticity and $\eta=\epsilon_0v$ now give \eqref{cancel}.

Dividing by the sine of the step as in Section~\ref{airy} gives a summed error bounded by
\[
 C_\alpha(h/r)\int_{Cr/2}^{2x_{\rm end}}(r/x+x^2+\tau )\frac{\dd x}{x}
 =O_\alpha(1/\mathcal R).
\]
The individual angle error divided by the step is $O(\mathcal R^{-2})$.

\subsection{Turning points and right normalization}
In the forbidden regions retain $M$. The charts for Section~\ref{airy} are as follows, up to translation and orientation.
\[
\begin{array}{lccccc}
\toprule
 &\text{coordinate}&l&A_*&\rho&\Lambda\\ \midrule
 T,J\text{ left}&x/r&r&r^2&1&r/h\\
 J\text{ right}&x/\sqrt r&\sqrt r&r&\sqrt r&r/h\\
 T\text{ right if }M/h\to\infty&(1-x)/r^2&r^2&r^2&1&r^2/h\\
\bottomrule
\end{array}
\]
The differences $D-2A$ are $M-4f$ for alternating $T$, $M-x^2$ for alternating left $J$, $x^4-M$ for right $J$. After division by $A_*\rho^2$ these have simple zeros with slopes bounded away from zero in the charts. They increase toward the corresponding forbidden endpoints. The absolute mesh error $O(h^2)$ is $O(A_*\delta^2)$ in each case, so the tail inequality from $z=1$ follows as well. On fixed chart continuations to the long part the indicated angle scales persist.

At the right endpoint take $(l_0,D_0)=(1,1-M)$ for $J$ and $(r^2,1)$ for $T$ when $M/h\to\infty$. The hypotheses of Section~\ref{start} follow from the displayed profiles. For $J$ there is a further forbidden interval $2\sqrt r\le x\le c$. Here $\kappa\asymp x$, $\Delta\asymp x^3$ by the two factors $x^4-r^2,x^2-r^2$, and their relative derivatives through order two are bounded by $C_i x^{-i}$. The ratio defect is $O(h^2/x^2)$ and the multiplier $e^{-2\kappa}(1+O(h/x))$. Since $h/x^2\le1/(4\mathcal R)$, induction gives ratio error $O(h^2/x^3)$ and sum $O(h/r)$. At $2\sqrt r$ this gives $O(\delta^2/\rho)$, preserved on the remaining compact forbidden chart by contraction $1-c'\rho$.

For $T$, on $t=1-x\ge C M$ up to $x=c$ we have $\sin\pt\asymp r/\sqrt t$ and $\dt\asymp r\sqrt t$. The step expansion costs $O(h^2/t^2)$ before division by the sine, by differentiating $p=2\arcsin(r/(2\sqrt f))$. Starting at $t_0$ with $h/t_0$ small, the total is $O(h/(r\sqrt{t_0}))$ and the individual ratio to the angle is $O(h^2/(r^2t_0))$. For $M/h\to\infty$ take $t_0=CM$.

\subsection{A turn within a bounded number of steps}
Now $\mu =M/(2h)\le \mu_0$ for a fixed positive $\mu_0$. This and the preceding divergent case suffice by subsequences. Choose a large fixed $R_L$ with $2\sqrt{R_L}-\pi/4\in\pi\mathbb Z$, $m=\lfloor R_L/\mu \rfloor$, $s=m+1/2$. Then $hm=O(R_L/\mathcal R^2)\to0$ and $\mu s=R_L+O_{\mu_0}(1)$. At $t_0=hs$ the preceding total error is $O(R_L^{-1/2})$. In this subsection take the mesh limit before sending $R_L$ to infinity.

Count inward from the last site in the original signs, with $y_0=1$. After division by $2h$ the edge is $c_l=l(1+O(hl+h^2))$, $c_0=0$, and the diagonal addition $V_l=O_\alpha(h)$. The flux satisfies
\[
 P_{l+1}=P_l+(V_l-\mu )y_l,\qquad y_{l+1}=y_l+P_{l+1}/c_{l+1},\qquad P_0=0.
\]
With $c_l=l,V_l=0$ the solution is the Laguerre polynomial $\mathcal L_l(\mu )$. Values and fluxes differ from this model by $O_{R_L}(hm)$ through $m$, also under linear interpolation of the coefficients. Indeed the flux is bounded by $C(l+1)(\mu +h)\max_{i\le l}|y_i|$, giving a maximum bounded by $\exp(Cm(\mu +h))$. Subtracting the summed flux formulas bounds the running maximum error by $E_{l+1}\le(1+C\mu )E_l+C_{R_L}(h+hl\mu )$. Sum this inequality and substitute back for the flux.

With $u=2\sqrt{s\mu }$ and $V=e^{-\mu /2}\mathcal L_m(\mu )$ the Laguerre equation gives
\[
 V''+V'/u+(1-u^2/(16s^2))V=0,\quad V(0)=1,\quad V'(0)=0.
\]
On $[0,1]$ integration of $(uV')'$ gives $C^1$ error $O(s^{-2})$ against the Bessel function $\mathrm J_0$. Beyond 1 the unperturbed equation for $\sqrt u V$ has coefficient $1+1/(4u^2)$ and bounded transfer and inverse by integrability of $u^{-2}$. Variation of constants gives an error for the value and derivative of $\sqrt u V$ of order $O(u_{\rm end}^3/s^2)=O_{\mu_0}(R_L^{-1/2})$. Thus by $m(\mathcal L_m-\mathcal L_{m-1})=\mu \mathcal L_m'$ and \cite[Sec.~10.17]{dlmf}, with $\psi=u-\pi/4$,
\[
 \left(\mathcal L_m,\frac{\mathcal L_m-\mathcal L_{m-1}}{\sqrt{\mu /s}}\right)
 =\frac{e^{\mu /2}}{\sqrt\pi(s\mu )^{1/4}}
 \left((\cos\psi,-\sin\psi)+O_{\mu_0}(R_L^{-1/2})\right).
\]
Returning to the discrete solution, the flux estimate gives the same pair for $y$ up to an additional error tending to zero for fixed $R_L$, since $m\sqrt{\mu /s}\asymp\sqrt{R_L}$.

The variations of $\mathcal L_0,\ldots,\mathcal L_m$ equal the number of zeros of $\mathcal L_m$ below $\mu $ by Sturm's theorem. This equals $\lfloor u/\pi+1/4\rfloor$ at the chosen cuts. Indeed the Bessel pair for $\sqrt u \mathrm J_0$ has norm bounded below by the inverse transfer bound. The continuous angles of the two pairs differ by $O_{\mu_0}(R_L^{-1/2})$ and are monotone since the equation coefficients are positive on this interval. Use $j_{0,i}=(i-1/4)\pi+O(1/i)$ from \cite[Sec.~10.21]{dlmf}. No zero crosses the cut during the coefficient interpolation by the value estimate, and internal zero entries have opposite neighbors.

For the phase comparison take $f=2t$ first. With $p_0(v)=\arccos(1-\mu /(2v))$ one has
\[
 \pi \mu /4+\int_{\mu /4}^s p_0(v)\dd v
 =s p_0(s)+\sqrt{\mu (s-\mu /4)}=2\sqrt{\mu s}+O(\mu ^{3/2}/\sqrt s).
\]
For the actual profile use $v=f(1-t)/(2h)$ and replace $\mu $ by $\mu -h/8$. The Jacobian and change of upper limit cost relative $O(hs)$ for the small angle integral extended by $\pi$ to the endpoint, by monotonicity. Changing $\mu $ costs $O_{R_L}(h/\mu )=o(1)$. Hence
\[
 \Phi_R=N\int_x^{\widetilde x_+}(\pi-\pt)\dd x+\pi/4
 =\pi(m+3/4)-2\sqrt{\mu s}+O_{\mu_0}(R_L^{-1/2})+o(1).
\]
After undoing alternation the sine gives $\cos\psi$. The last small step is $\sqrt{\mu /s}(1+O_{\mu_0}(R_L^{-1})+o(1))$, and the amplitude change $O(1/s)$ divided by that step is $O(R_L^{-1/2})$. Thus the second coordinate also agrees. The same change of variable, using $\int_0^1\operatorname{arcosh}(2/v-1)\dd v=2$, gives
\[
 I_T/h=\mu /2+O(h\mu ^2),\qquad \dt=4h\sqrt{\mu s}(1+O_{\mu_0}(R_L^{-1})+o(1)).
\]
Consequently $2F_0\dt^{-1/2}$ matches the Laguerre amplitude. The alternating count is $m-\lfloor u/\pi+1/4\rfloor=\lfloor m+3/4-u/\pi\rfloor$ at the separated cut. Finally $h\sum_{l\le m}y_l^2/F_0^2=O_{R_L}(1/\mu )=O_{R_L}(1/(r\mathcal R))$.

\subsection{Joining and averaging}\label{join}
On a common pair of sites with $Dr\le x\le2Dr$ for large fixed $D>C$, the alternating $T$ phases from each turn are the integrals of $\pi-\pt$ in mesh units plus $\pi/4$. Their sum $P$ is constant. The two sine and cosine bases on this pair are related exactly by the orthogonal reflection coming from $\Phi_R=P-\Phi_L$. Thus proportional solutions with coefficient angles $o(1)$ give $P=m\pi+o(1)$ for an integer $m$, and the two amplitude moduli agree to relative error $o(1)$ for the same solution. For $J$ the amplitude conclusion still holds since multiplication by $(-1)^i$ changes the angle to its supplement with an orientation reversal and a constant shift.

The step for $T$ on this pair is separated from zero and $\pi$. Choose a node where both sines are bounded away from zero. Counting from each side gives the two floors of the perturbed phases divided by $\pi$, whose sum is $m-1$. By Sturm oscillation with positive edges this equals $n-k$. Since $P=N\pi(1-Q(\mt))+\pi/2$, we obtain \eqref{shift}.

On the long part $h\sum\dt^{-1}=L_F(M)(1+o(1))$. Indeed $L_F\sim\log(8/r)/(2r)$ by \eqref{qs}, the omitted integrals cost $O(1/r)$ by the charts and $1/(r\sqrt t)$ on the right of $T$, and the rectangle error is $O(h/r^2)$ by variation. For twice the wave phase $\phi_i$, on $[X,2X]$ the reciprocal of $e^{i(\phi_{i+1}-\phi_i)}-1$ is $O(X/r)$ with derivative $O(1/r)$ in the continuous starting point. After multiplication by $\dt^{-1}$ both maximum and variation are $O(1/r^2)$. Summation by parts costs $O(h/r^2)$ per block, hence relative $O(h/r)$ in total. Coefficient perturbations are bounded using the nonoscillating sum. Outside this part the mass in units $h/F_0^2$ is $O_{R_L}(1/r)$ by Section~\ref{airy}, integrating the allowed bound $C/(A_*\rho\sqrt{|s|})$ and the right-hand bounds above. Divide by $L_F$ first, then let $R_L$ increase if needed. The average of the squared sine is $1/2$, proving \eqref{mass}.

Finally $Q(M)\sim r\log(8e/r)/\pi$, so $M_k/M\to1$ by comparison at fixed multiples. By \eqref{qs},
\[
 N|S(M)-S(\mt)|=O(\mathcal R^{-1}),\qquad
 N|S(\mt)-S(M_k)|=o(1/\log(8/r)).
\]
Thus \eqref{actual} holds with $M_k$. Dropping the shift in the count would cost $\sim\log(8/r)/(8\pi \mathcal R)$, which can diverge, for example at $k=\lfloor(\log N)^{3/2}\rfloor$.

\section{The approach to the smallest levels}\label{low}
As the two turns of each recurrence approach one another, the original coordinates no longer separate them uniformly. We choose a different length for each recurrence and show that both comparisons are governed by $\Lambda=N(1-M)$. We first bound this quantity from below using the level index.

Take $N^{1/4}\le j=o(N)$ and put $\delta_M=1-M$, $x_*=1/\sqrt2$. Since $k/n\to1$, we have $\delta_M\to0$. To show $\Lambda=N\delta_M\gtrsim j$, alternate signs in $T$ and consider $1-h^4T$ in this gauge. Its difference form has edge weights $A_h$ and extra diagonal $(1-2x^2)^2+O_\alpha(h^2)$. Thus $\delta_M\ge-Ch^2$. Set $D_1=\delta_M+(C+1)h^2$. Outside $|x-x_*|\le C_1\sqrt{D_1}$ the diagonal addition exceeds $\delta_M$ for large fixed $C_1$. Remove the two links crossing this block. Inside, the edges are bounded below and the extra diagonal is at least $-Ch^2$. The free chain estimate of Section~\ref{top} gives at most $C_2(1+ND_1)$ levels up to $\delta_M$ inclusive. The min--max principle gives the desired bound and eventual positivity.

The charts now have a common $\Lambda$:
\[
\begin{array}{lccccc}
\toprule
 &\text{coordinate}&l&A_*&\rho&\text{limiting turns}\\ \midrule
 T&(x-x_*)/\sqrt{\delta_M}&\sqrt{\delta_M}&1&\sqrt{\delta_M}&\pm1/(2\sqrt2)\\
 J&(1-x)/\delta_M&\delta_M&\delta_M&1&1/4,\ 1/2\\
\bottomrule
\end{array}
\]
Use the original $M$ throughout. The differences $D-2A$ are $(1-2x^2)^2-\delta_M$, $M-x^2$ and $x^4-M$ in the same gauges as before. After scaling they have simple zeros, are increasing into the forbidden regions and dominate the $O(h^2)$ coefficient errors from $z=1$ outward. In the interior of the charts away from the turns the sine is comparable to $\rho$. The right endpoint pairs $(l_0,D_0)$ from Section~\ref{start} are $(1,M)$ and $(\delta_M,1)$. In particular the vanishing $D(1)=\delta_M$ for $J$ is absorbed by the change of units. Both starting errors $O(\delta_0^{1/3})$ are $O(\omega)$.

For $T$ one must also cross $C\sqrt{\delta_M}\le \upsilon =x-x_*\le c$. Here $\kappa,\Delta\asymp \upsilon $ with relative derivatives $O(\upsilon ^{-i})$ for $i=1,2$. The ratio defect is $O(h^2/\upsilon ^2)$ with multiplier $e^{-2\kappa}(1+O(h/\upsilon ))$. Since $h/\upsilon ^2=O(1/\Lambda)$ the error is $O(h^2/\upsilon ^3)$ by induction and the sum $O(h/\delta_M)$. At the chart entrance this gives $O(\delta^2/\rho)$ as required.

The reflection in Section~\ref{join} acts on coefficients exactly, so the small angle of $T$ entails no additional division by its sine. In the middle third of its allowed interval the step is comparable to $\rho\to0$ and the accumulated phase to $\Lambda\to\infty$. We can therefore join at a node with both sines separated from zero. The same count gives
\begin{equation}\label{lowercount}
 N(1-Q(M))=j+1/2+O_\alpha(\Lambda^{-1/4}).
\end{equation}
For mass normalization $l/(A_*\rho)=1$ in both charts. The omitted integrals cost $O(\sqrt{s_0})$ and the rectangle error is $O(\delta/\sqrt{s_0})$ by variation. For the doubled phase the quotient of $\Delta^{-1}$ by the exponential step minus one has size $O(1/(A_*\rho^2 |s|))$ and derivative in the chart $O(1/(A_*\rho^2 |s|^2))$. Thus summation by parts costs $O(1/(\Lambda s_0))$. The windows and tails cost $O(\Lambda^{-1/3}\sqrt R)$ as proved above. All are $O(\Lambda^{-1/4})$, since $s_0\asymp\Lambda^{-1/2}$. This proves \eqref{mass} and \eqref{actual} with that error, as $L_F\asymp1$.

We record the action expansion needed to transfer \eqref{lowercount}. For this expansion alone write $v=1-Q(M)$. Then
\begin{align}
 v&=\frac{\delta_M}{2\sqrt2}(1+11\delta_M/32+O(\delta_M^{3/2})),\nonumber\\
 \frac{\dd S}{\dd Q}&=\log(16\sqrt{2}/v)-9\sqrt2\,v/16+O(v^{3/2}),\label{end}\\
 S_1-S(M)&=v\log(16\sqrt{2}\,e/v)-9\sqrt2\,v^2/32+O(v^{5/2}).\nonumber
\end{align}
Indeed substitute $m=(1-\sqrt{\delta_M})/(1+\sqrt{\delta_M})$ in \eqref{qs}. Use
$2K(u)/\pi=1+u/4+9u^2/64+O(u^3)$ and
$(\pi/2)K(1-u)/K(u)=\log(4/\sqrt u)-u/4-13u^2/128+O(u^3)$
from the elliptic expansions \cite[Secs.~19.5,19.12]{dlmf}. This gives $Q'=(1+11\delta_M/16+O(\delta_M^{3/2}))/(2\sqrt2)$ and $\dd S/\dd Q=\log(64/\delta_M)-5\delta_M/8+O(\delta_M^{3/2})$. Integration and substitution give \eqref{end}. In particular $\Lambda\asymp j$. We have proved
\begin{equation}\label{near}
 \log\lambda_{n-j}=\log(2\pi)-NS(M_{n-j})
 +O_\alpha(j^{-1/4}\log(eN/j)).
\end{equation}

\section{The factorial correction}\label{bottom}
At a bounded number of levels from the bottom even the action at the correct half index needs a correction. We determine it directly from the inverse. The key step is to isolate a product of eigenvalues from a sum over index sets, keeping the first error from this replacement.
\begin{proposition}\label{fixed}
For fixed $\alpha>0$ and $0\le j=o(N^{1/3})$,
\begin{equation}\label{fact}
 \lambda_{n-j}=2\pi\sqrt{2\pi\cdot16\sqrt{2} N}\,e^{-NS_1}
 \frac{(16\sqrt{2} N)^j}{j!}(1+O_\alpha((j+1)^3/N)).
\end{equation}
For fixed $j$ the logarithm of the ratio to the leading expression is
\begin{equation}\label{corr}
 \frac{\sqrt2}{64N}\big[32(\alpha-1)^2-25-18j(j+1)\big]+O_{\alpha,j}(N^{-2}).
\end{equation}
\end{proposition}
\begin{proof}
The Cauchy inverse formula (see also \cite{choi} for $\alpha=1$) gives $H^{-1}=DHD$ with
\[
 D_i=(-1)^i\frac{\Gamma(n+i+\alpha)}
 {\Gamma(i+\alpha)\Gamma(i+1)\Gamma(n-i)} .
\]
Let $\nu_i=1/\lambda_{n-i+1}$ decrease and $e_r$ be their elementary symmetric functions. Here $r$ is an integer. The Cauchy determinant at $x_i=(i+\alpha/2)/N$ gives
\begin{equation}\label{minors}
 e_r=\frac1{r!}\sum_{i_1,\ldots,i_r}\prod_l\frac{D_{i_l}^2}{2Nx_{i_l}}
 \prod_{l<m}\left(\frac{x_{i_l}-x_{i_m}}{x_{i_l}+x_{i_m}}\right)^2 .
\end{equation}
Put $\phi(x)=(1+x)\log(1+x)-2x\log x-(1-x)\log(1-x)$. Its unique maximum is at $x_*=1/\sqrt2$, with $2\phi(x_*)=S_1$, $\phi''(x_*)=-4\sqrt2$. Stirling's formula gives $\log|D_i|=N\phi(x_i)+O_\alpha(\log N)$ globally and locally around $x_*$
\[
 D_i^2=(2\pi)^{-2} e^{2N\phi(x_i)}
 \exp\{s_1(x_i)/N+O_\alpha(N^{-2})\},\]
\[s_1(x)=-\frac1{12(1+x)}+\frac1{12(1-x)}-\frac{2\mathsf B_2(\alpha/2)}x ,
\]
where $\mathsf B_2(t)=t^2-t+1/6$. The four gamma arguments are $N(1+x)+1/2,Nx+\alpha/2,Nx+1-\alpha/2,N(1-x)+1/2$.

Use the increasing local coordinate $2\phi(X(\zeta ))=S_1-\zeta ^2/2$, $X(0)=x_*$, $X'(0)=w=(8\sqrt2)^{-1/2}$. Set $y=\sqrt N \zeta $ and give each retained site $|\zeta _i|\le\eta$ weight $d_i=1/(\sqrt N X'(\zeta _i))$. The Gaussian reference value is
\[
 E_r=\left(\frac{e^{NS_1}}{2\pi\sqrt{2\pi\cdot16\sqrt{2} N}}\right)^r
 (16\sqrt{2} N)^{-r(r-1)/2}\prod_{l=0}^{r-1}l!.
\]
Indeed one site supplies $e^{NS_1}w/(8\pi^2 x_*\sqrt N)$ after extracting $d_i$, a pair gives $w^2/(4x_*^2N)=1/(16\sqrt{2} N)$ times its squared difference in $y$, and the Gaussian Vandermonde integral divided by $r!$ is $(2\pi)^{r/2}\prod_{l<r}l!$ by the monic Hermite norms. Terms with a site outside the chart cost at most $\exp(rNS_1-cN+O_\alpha(r\log N))$ since the pair factors are at most one. This is exponentially small relative to $E_r$ for $r=o(N^{1/3})$.

The logarithmic perturbation of the Gaussian integrand is
\[
 \sum_l W(\zeta _l)+\sum_{l<m}G(\zeta _l,\zeta _m)+N^{-1}\sum_l s_1(X(\zeta _l))+O_\alpha(r/N^2),
\]
where
\[
 W(\zeta )=\log\frac{x_*X'(\zeta )}{wX(\zeta )},\qquad
 G(\zeta ,v)=2\log\frac{X(\zeta )-X(v)}{w(\zeta -v)}-2\log\frac{X(\zeta )+X(v)}{2x_*}.
\]
These functions are analytic across the diagonal. Their linear term in the sum is $u\sum y_l$ with $u=O(r/\sqrt N)$. The remaining terms have modulus at most $C_\alpha(r/N)(1+\sum y_l^2)$. Bound on both sides by Gaussian weights of precision $\varpi=1\pm 2C_\alpha r/N$ with tilt $u$. The full integral ratios are $\varpi^{-r^2/2}\exp(ru^2/(2\varpi))=\exp(O_\alpha(r^3/N))$ by translation and scaling.

To justify the replacement of the mesh sum by the Gaussian integral, we need estimates uniform in $r$. Put $g=P e^{-\varpi y^2/4+uy/2}$ for real $\deg P<r$. The Hermite recurrences after translation and scaling imply
$\|g'\|_2+\|yg\|_2\le C\sqrt r\|g\|_2$, $\|g''\|_2\le Cr\|g\|_2$.
Thus $\|(g^2)''\|_1\le Cr\|g\|_2^2$. For $F(x)=g(y(x))^2y'(x)$, the chain rule gives $\int|F''|\le C(Nr+\sqrt{Nr}+1)\|g\|_2^2$ on the retained cells, since $y'\asymp\sqrt N$ and its first two derivatives are $O(\sqrt N)$. Midpoint quadrature costs at most $CN^{-2}\int|F''|$. The omitted tails $|y|\ge c\sqrt N$ cost $O(r/N)\|g\|_2^2$ by the bound on $yg$. Consequently the discrete Gram form in a continuous orthonormal basis lies between $(1\pm Cr/N)I$. Taking determinants by Cauchy--Binet gives a logarithmic error $O(r^2/N)$, proving $\log(e_r/E_r)=O_\alpha(r^3/N)$.

Let $P_r=\prod_{i\le r}\nu_i$, $P_0=1$. Terms using an index above $r$ have sum at most $e_{r-1}\sum_{i>r}\nu_i$. Every $r$-set leaves at least this tail sum available for one more index. Hence
\[
 0\le1-P_r/e_r\le(r+1)e_{r+1}e_{r-1}/e_r^2=O(r^2/N).
\]
Taking $P_j/P_{j+1}$ proves \eqref{fact}.

For fixed $r$ the mesh error improves to $O_{\alpha,r}(N^{-2})$. Insert smooth cutoffs equal to one near $x_*$ inside the chart, discarding the uniform $O(N^{-2})$ weight error by positivity. After extracting the reference scale the mixed fourth derivatives in any $s$ distinct original variables have $L^1$ norms $O_r(N^{2s})$ by Gaussian decay and the chain rule. In Poisson summation four integrations by parts per nonzero frequency give the summable bound $O_r(N^{-2s}\prod_{m_i\ne0}|m_i|^{-4})$.

Write $W=W_1\zeta +W_2\zeta ^2+\cdots$, $G=\mathcal T_1(\zeta +v)+U(\zeta ^2+v^2)+V \zeta v+\cdots$. Expansion of the inverse coordinate gives
\begin{align*}
 X(\zeta )&=x_*+w\zeta -\zeta ^2/48-19\cdot2^{3/4}\zeta ^3/2304+O(\zeta ^4),\\
 W_1&=\mathcal T_1=-2^{3/4}/3,\quad W_2=-13\sqrt2/576,\quad
 U=-5\sqrt2/288,\quad V=-\sqrt2/96.
\end{align*}
The normalized Gaussian expectations of $\sum y_i^2$ and $(\sum y_i)^2$ are $r^2$ and $r$ by differentiation of the shifted integral. Odd terms vanish. Taylor expansion through degree three in $N^{-1/2}$ leaves an integrable fourth-order remainder bounded by a polynomial times a Gaussian for fixed $r$. Hence $\log(e_r/E_r)=\mathfrak B_r/N+O_{\alpha,r}(N^{-2})$, with
\begin{align*}
 \mathfrak B_r&=rs_1(x_*)+r^2(W_2+(r-1)U)+V(r-r^2)/2+r(W_1+(r-1)\mathcal T_1)^2/2\\
 &=\frac{\sqrt2\,r}{64}[-32\alpha^2+64\alpha+6r^2-11].
\end{align*}
By \eqref{fact}, $\nu_{r+1}/\nu_r=r/(16\sqrt{2} N)+O_r(N^{-2})$ for fixed $r\ge1$. In $e_r/P_r$ this is the contribution of replacing $r$ by $r+1$. Terms with an index at least $r+2$ contribute at most $e_{r-1}(r+2)e_{r+2}/(P_r e_{r+1})=O_r(N^{-2})$, and omitting an earlier index from the first $r+1$ also costs $O_r(N^{-2})$. Thus $\log(P_r/E_r)=(\mathfrak B_r-r/(16\sqrt2))/N+O_{\alpha,r}(N^{-2})$, including $r=0$. Taking the difference gives \eqref{corr}.
\end{proof}

By \eqref{end} at $v=l_j/N$, the ratio of \eqref{fact} to $2\pi e^{-NS(M_k)}$ is $R_j(1+O_\alpha((j+1)^3/N))$. For fixed $j$, combining \eqref{corr} with the quadratic term in \eqref{end} gives
\begin{equation}\label{direct}
 \log\frac{\lambda_{n-j}}{2\pi e^{-NS(M_k)}R_j}
 =\frac{D_\alpha}{N}+O_{\alpha,j}(N^{-3/2}),\qquad
 D_\alpha=\frac{\sqrt2}{128}(64(\alpha-1)^2-41).
\end{equation}
The cancellation of $j$ uses $l_j^2-j(j+1)=1/4$.

\section{One rule and its accuracy}\label{finish}
The count point $M_k$ and the root $\widehat M$ agree to different orders in different parts of the spectrum. We compare their actions before taking a uniform limit, then track the error at the last levels where the derivative of the action is largest.
\begin{proof}[Proof of Theorem~\ref{main}]
Write $y=S(M)/\pi$. From \eqref{qs} near zero,
\[
 y=r+r^3/16+O(r^5),\qquad
 \frac{\dd(\pi Q)}{\dd y}=\frac{\pi K(1-m)}{2K(m)}
 =\log(8/y)-y^2/4+O(y^4).
\]
Indeed $m=r^2/4+r^4/8+O(r^6)$ and one uses the same elliptic ratio as in \eqref{end}. For $a=Ny=o(N)$ this yields
\begin{equation}\label{cube}
 \pi NQ(M)=a\log(8eN/a)-a^3/(12N^2)+O(a^5/N^4).
\end{equation}
The derivative of the remainder is $O(a^4/N^4)$. Put $\eta_\alpha=\theta_\alpha-\theta_\alpha^\infty$. Stirling's formula gives $\eta_\alpha(a)=O_\alpha(1/a)$, $\eta_\alpha'(a)=O_\alpha(1/a^2)$ at infinity. For bounded $a$ the derivative of the left side of \eqref{rule} is $\log N+O_\alpha(1)$ by cancellation. From a large constant to $\sqrt N$ use \eqref{cube}. Above $\sqrt N$ and while $N(1-Q)\ge1/4$ the derivative of $\pi NQ$ is bounded below by $c/\log N$ by \eqref{end} and positivity in the interior. In the remainder of the interval the left side exceeds every target by at least $\pi/4-O_\alpha(1/N)$. At zero the target exceeds the left limit by $(k-1/2)\pi-\theta_\alpha(0)>0$. This proves existence and uniqueness.

For $k\le C_0\log N$ with $C_0$ fixed, the root stays bounded by comparison at a fixed $a>\pi C_0$. Equation \eqref{cube} reduces \eqref{rule} to $a\log N+\theta_\alpha(a)=(k-1/2)\pi+O_{\alpha,C_0}(N^{-2})$. The root differs from that in \cite[Theorem 1.1]{upper} by $O_{\alpha,C_0}(N^{-2}/\log N)$, giving the relative formula since $R_j\to1$.

For $k/\log N\to\infty$, $k/n\to0$, comparing at bounded $a$ and fixed positive $a/N$ gives $a\to\infty$, $a=o(N)$. Then $N(Q(\widehat M)-Q(M_k))=O_\alpha(1/a)$, $\widehat M/M_k\to1$ and the change in $NS$ is $O_\alpha(1/(a\log(8/r)))$. Apply Section~\ref{top} and $\pi\sech(\pi a)=2\pi e^{-\pi a}/(1+e^{-2\pi a})$.

On a compact interior fraction of the spectrum the change in $NS$ is $O_\alpha(1/N)$, so \cite[Theorem 1.1]{central} applies. For $j=o(N)$, $a\asymp N$, the change in $NQ$ is $O_\alpha(1/N)$ and that in $NS$ is $O_\alpha(\log N/N)$ by \eqref{end}. Apply Section~\ref{bottom} for $j<N^{1/4}$ and \eqref{near} otherwise, using $R_j\to1$ in the latter case. Every sequence violating \eqref{full} would have a subsequence of one of these types.
\end{proof}

\begin{proposition}\label{rate}
For each fixed $j\ge0$ put $\mathcal B_\alpha=(\alpha-1)^2/2-7/24$. Then
\[
 N\log\frac{\lambda_{n-j}}{\pi\sech(\pi a)R_j}
 =D_\alpha-\frac{\mathcal B_\alpha}{S_1}\log\frac{16\sqrt{2} N}{l_j}+o(1).
\]
\end{proposition}
\begin{proof}
The coefficient of $1/a$ in $\Im\log\Gamma(v+ia)$ is $-\mathsf B_2(v)/2$. Thus for $b>0$ the coefficient in $\eta_\alpha$ is $-\mathsf B_2(1)+\mathsf B_2(1/2)+\mathsf B_2(b)/2=\mathcal B_\alpha$. At $b=0$ it is $-\mathsf B_2(1)/2+\mathsf B_2(1/2)=-1/6$, again $\mathcal B_\alpha$. The remainder is $O_\alpha(a^{-3})$. Since $S(\widehat M)=S_1+O_j(\log N/N)$,
\[
 N(Q(\widehat M)-Q(M_k))=-\mathcal B_\alpha/(NS_1)+O_{\alpha,j}(\log N/N^2).
\]
Throughout the connecting interval $\dd S/\dd Q=\log(16\sqrt{2} N/l_j)+O_{\alpha,j}(1/N)$ by \eqref{end}. Add $N(S(\widehat M)-S(M_k))$ to \eqref{direct} and use the exponentially small secant correction.
\end{proof}
For $\mathcal B_\alpha\ne0$ this gives a lower bound of order $(\log N)/N$ for the maximum in \eqref{full}. A matching upper bound for the maximum remains open.

\paragraph{How far can the top equation be shortened?}
In the intermediate regime of Section~\ref{top} let $a_0$ be the small solution of $a_0\log(8eN/a_0)=\pi(k+\alpha/2-1)$. Comparing at fixed multiples first gives $a/a_0\to1$. By \eqref{cube} and the mean value theorem,
\[
 \log\frac{\lambda_k}{2\pi e^{-\pi a_0}}
 =-\frac{\pi a_0^3(1+o(1))}{12N^2\log(8N/a_0)}+o(1).
\]
Thus the shortened expression has relative error $o(1)$ precisely when $a_0=o(N^{2/3}(\log N)^{1/3})$. At $a_0\sim \beta_0 N^{2/3}(\log N)^{1/3}$ for $\beta_0>0$ the ratio tends to $e^{-\pi \beta_0^3/4}$. The stricter scale $a_0=o(N^{2/3})$ is required to neglect the cubic term in the phase itself.

\section{Numerical checks}
We test the count using only the tridiagonal problem and the last level using the inverse Hilbert matrix. These computations separate phase errors from normalization errors. Figures~1 and~2 give a third check by direct diagonalization.
For $\alpha=1$ the table gives $NQ-k+1/2$ with arguments $M$ and $\mt$. A Sturm count uses the tridiagonal matrix only. The first two rows have fixed index, outside the moving regime of \eqref{shift}. The remaining rows use $k=\lfloor\sqrt n\rfloor$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$&$k$&original&shifted\\\midrule
2000&5&0.328269&0.068873\\
2000000&5&0.873110&0.123496\\
2000&44&0.020833&0.005313\\
20000&141&0.008561&0.001914\\
200000&447&0.003448&0.000687\\
2000000&1414&0.001354&0.000243\\\bottomrule
\end{tabular}
\end{center}
At $j=0$ we compute the largest inverse eigenvalue by nine power iterations with 45 decimal digits. The actions are integrated independently. Entries are $N$ times the log ratio to the models in \eqref{direct} and \eqref{full}. The last column uses Proposition~\ref{rate} without its remainder.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&$\alpha$&direct action&full rule&prediction\\\midrule
100&0.5&$-0.27731$&0.12573&0.12160\\
200&0.5&$-0.27676$&0.15691&0.15443\\
100&1&$-0.45486$&0.25067&0.24339\\
200&1&$-0.45393$&0.30511&0.30074\\
100&2&0.25537&$-0.24877$&$-0.24360$\\
200&2&0.25474&$-0.28752$&$-0.28441$\\\bottomrule
\end{tabular}
\end{center}
The ancillary scripts provide diagnostics without interval guarantees. The large tridiagonal tests do not evaluate the eigenvalues of $H$ directly.

\paragraph{A conjectured rate for the tridiagonal phase.}
For $M$ from $h^4T$ and $\mt>0$, put
\[
 a_T=N\sqrt{\mt},\qquad
 E_{n,k}=NQ(\mt)+\frac{\theta_\alpha(a_T)-\theta_\alpha^\infty(a_T)}{\pi}
 -(k+\alpha/2-1).
\]
Here $a_T$ differs from the parameter in \eqref{rule}. The conjecture under test is $E_{n,k}=O_\alpha(N^{-2})$ uniformly for $k=o(N)$. At $\alpha=1$ we use a Sturm count in extended precision and evaluate the phase and count integral at 46 decimal digits. The table reports scaled residuals.
\begin{center}
\begin{tabular}{rrrr}
\toprule
&\multicolumn{3}{c}{$N^2 E_{n,k}$}\\
$n$ & $k=1$ & $k=\lfloor\sqrt n\rfloor$ & $k=\lfloor n^{3/4}\rfloor$\\\midrule
500 & $-4.65$ & 0.96 & 3.80\\
2000 & $-5.88$ & 2.16 & 11.75\\
8000 & $-7.23$ & 4.66 & 35.47\\
32000 & $-8.70$ & 9.76 & 105.93\\
128000 & $-10.29$ & 20.24 & 313.36\\\bottomrule
\end{tabular}
\end{center}
The growth in both moving columns argues against the proposed uniform rate. Even at $k=1$ the scaled residual drifts. Finite tests cannot disprove boundedness, and the proof of Theorem~\ref{main} uses no such bound.

\appendix
\section{A local law for weighted Cauchy matrices}
The factorial arises from the Gaussian integral in \eqref{minors}. We state sufficient hypotheses under which its first change with the index can also be computed. Let $\mathcal K_{ij}=\sqrt{d_i d_j}/(x_i+x_j)$ with distinct positive nodes and positive weights, and use $\lambda_i$ for its decreasing eigenvalues. Write
\[
 \mathcal D_i=\frac{\prod_m(x_i+x_m)}{\prod_{m\ne i}(x_i-x_m)},\qquad
 w_i=\frac{\mathcal D_i^2}{2x_i d_i}.
\]
Inverting the unweighted Cauchy matrix and conjugating by the inverse weights gives \eqref{minors} for $\mathcal K^{-1}$ with individual factors $w_i$.

\begin{proposition}
Suppose $x_i=x(t_i)$ on $n$ consecutive sites of mesh $1/n$ covering a fixed neighborhood of $t_*$. There suppose
\[
 w_i=C_n e^{nV(t_i)}\mathcal A(t_i)(1+\mathcal B(t_i)/n+O(n^{-2})),
\]
uniformly, with analytic $x,V,\mathcal A,\mathcal B$, $x'(t_*)>0$, $\mathcal A>0$, $V'(t_*)=0$, $V''(t_*)<0$. Outside each fixed neighborhood assume $w_i/(C_ne^{nV(t_*)})\le e^{-cn}$ for some neighborhood-dependent $c>0$. Write $V(t(\zeta ))=V(t_*)-\zeta ^2/2$ on the increasing branch through $t_*$ and
\[
 x(t(\zeta ))=x_*+w\zeta +u\zeta ^2+v\zeta ^3+O(\zeta ^4),\quad
 \Lambda_n=4nx_*^2/w^2,\]
\[ \mathcal T_1=2u/w-w/x_*,\quad
 U=2v/w-u^2/w^2-u/x_*+w^2/(4x_*^2).
\]
For fixed $j\ge1$,
\begin{align*}
 \lambda_{n-j}/\lambda_{n-j+1}&=(\Lambda_n/j)(1+O_j(n^{-1})),\\
 \log\frac{j\,\lambda_{n-j}/\lambda_{n-j+1}}{\lambda_{n-1}/\lambda_n}
 &=-6(j-1)(U+\mathcal T_1^2/2)/n+O_j(n^{-2}).
\end{align*}
\end{proposition}
\begin{proof}
Repeat the fixed-$r$ calculation of Section~\ref{bottom} with $X=x\circ t$. The one-site function is now the logarithm of $\mathcal A(t(\zeta ))t'(\zeta )$ relative to its value at zero. The two-site function is unchanged in terms of $X$. Its linear and pure quadratic coefficients are $\mathcal T_1,U$ by expansion. The leading sum is $C_{*,n}^r\Lambda_n^{-r(r-1)/2}\prod_{i<r}i!$ for a common one-site factor $C_{*,n}$. The two Gaussian moments from Section~\ref{bottom} show that the coefficient of $1/n$ in the logarithm is a polynomial of degree at most three in $r$, with cubic coefficient $U+\mathcal T_1^2/2$. Replacing the sum by the leading product subtracts $r/\Lambda_n+O_r(n^{-2})$ from the logarithm. Taking the negative second difference at $j$ and subtracting its value at one eliminates the contributions of degree at most two and gives the stated coefficient.
\end{proof}
In particular the cubic coefficient of the inverse coordinate can involve the fourth derivative of $V$. This local result does not require a bulk asymptotic for the new grid.

\section*{Use of AI}
ChatGPT assisted with arguments, numerical calculations and drafting. Claude contributed the proposed phase matching, independent tests and checks of selected arguments. This working draft has not been peer reviewed or formally verified.

\end{document}